\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[hmargin=0.98in,top=0.9in,bottom=0.91in,headheight=14pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,tabularx,array,enumitem}
\usepackage{tikz,xcolor,graphicx,caption,fancyhdr,needspace,placeins}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{163746}
\definecolor{accent}{HTML}{166E6E}
\definecolor{rust}{HTML}{A54E36}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,bookmarksnumbered=true,pdfborder={0 0 0}]{hyperref}
\hypersetup{pdftitle={Local recolouring freedom in square-lattice percolation maps},pdfsubject={Proposed proofs in measurable combinatorics},pdfauthor={Proofs and People project draft}}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}

\numberwithin{equation}{section}
\setlist{topsep=4pt,itemsep=2pt,parsep=0pt}
\begin{document}
\thispagestyle{plain}
{\color{accent}\sffamily\small\bfseries PROOFS \& PEOPLE\enspace /\enspace PROPOSED PROOF}\par
\vspace{.6em}
{\color{ink}\raggedright\fontsize{24}{27}\selectfont\bfseries Local recolouring freedom in square-lattice percolation maps\par}
\vspace{.4em}
{\small 23 November 2026}\par
\vspace{.55em}\hrule\vspace{.65em}
\par\medskip{\small\noindent\textbf{Offered by Jonathan A. Noel, University of Victoria.} I am giving this draft away under \href{https://creativecommons.org/publicdomain/zero/1.0/}{\underline{CC0}}. If you check, develop and write up the proof, you are welcome to publish the resulting paper under your own names. A personal acknowledgement to me is optional. Please visit \href{https://proofsandpeople.org/\#P000041}{\underline{Proofs and People project P000041}} to join the team or volunteer to coordinate it.\par}\medskip

In the map formed by contracting the open clusters of square-lattice Bernoulli bond percolation, almost surely every four-colouring of every infinite connected subgraph admits infinitely many disjoint finite two-colour switches. For subgraphs through the origin cluster, the sharp worst-case order of the logarithm of the number of recolourings that agree outside a radius-$R$ box is $R$ below criticality and $\log R$ at criticality. For $1/2<p<1$ this logarithm can diverge arbitrarily slowly. On the full map, for every $0<p<1$, the logarithm instead has order $R^2$. These bounds are uniform over the initial colouring.\par

\section{Finite Kempe switches below criticality}\label{sec:freedom}
\begingroup

Fix $0\le p<p_c=1/2$. Retain each edge of the square lattice independently
with probability $p$, contract the connected open clusters, discard loops
and retain a single edge between each pair of adjacent clusters. Call the
result $Q_p$. All its clusters are finite almost surely. Hsu, Sium and
Thornton ask whether $Q_p$ admits a proper four-colouring as a factor of
independent labels \cite{hst}. This note rules out an infinite subgraph
whose entire four-colouring is forced up to permutation. It leaves open
whether a constraint on some of its vertices could prevent a factor colouring.

The triangular lattice admits a frozen four-colouring, as illustrated by
Alon, Brice\~no, Chandgotia, Magazinov and Spinka \cite{ABCMS}. Their
finite edge criterion for a Kempe switch is related to the component count
below. Here the geometric issue is to make that count effective on every
infinite subgraph simultaneously.

A two-colour component, also called a Kempe component, is a connected
component of the subgraph induced by two specified colours. A proper
four-colouring is frozen if every distinct proper four-colouring differs from it on infinitely many vertices. Agreement off a box means agreement on all represented lattice sites outside it, including those in a cluster that also meets the box.
\begin{theorem}\label{freedom:thm:pathwise}
For each $0\le p<p_c$, almost surely the following holds simultaneously for every
infinite connected subgraph $H$ of the quotient and every proper four-colouring
of $H$. For some pair of colours the subgraph on those colours has infinitely
many finite connected components. In particular $H$ has continuum many
four-colourings, and every four-colouring admits changes on infinitely many
pairwise disjoint finite sets. More quantitatively, there is $c(p)>0$ such
that for every sufficiently large $R$ and every such $H$ meeting $B_{R/128}$
at an anchor, at least $2^{cR}$ proper colourings agree with the given
colouring off $B_R$. The exponent can also be taken to be $c$ times the
number of $H$-anchors in $B_{R/64}$.
\end{theorem}

\begin{proof}
\emph{Plane drawing.}
Use a polygonal disk in the $1/10$-neighbourhood of a spanning tree of each
cluster, obtained by thickening its vertices and edges. Distinct disks are
disjoint. Take a lattice vertex of each cluster as its anchor. Between
adjacent clusters retain one of their lattice bonds and truncate its ends
at the disks' boundaries. Inside each disk, join its attachment points to
its anchor by an embedded star respecting their boundary order. Use the
ordinary straight local drawing for singleton clusters. The result is a
proper locally finite plane drawing, as any compact set meets only finitely
many lattice tree pieces and joining segments. In particular a drawn edge
lies within distance two of the union of its incident clusters and their
chosen joining bond. Use the $\ell^\infty$ metric and write $B_s(x)=x+[-s,s]^2$, omitting $x$ when it is
zero. Constants may depend on $p$.

\emph{Protected faces.} Call a unit face \emph{protected} if its four boundary vertices are
singletons and support four vertex-disjoint rays in the quotient. We use
faces in the interior of a fixed all-singleton neighbourhood, so that their
ordinary plaquette interiors are faces of the chosen drawing. No simple
triangle in the full quotient can enclose an interior point of a protected
face. Indeed, the interior of the face lies on a single side of the triangle.
If it were on the bounded side, all four corners would be on its closure and
the four rays would meet the three vertices of the triangle. Here properness
of the drawing ensures that a ray leaves every bounded set.

Each lattice site $x$ has a fixed positive probability of supporting a
protected face at its northeast plaquette. From the southwest, southeast,
northeast and northwest corners respectively take straight lattice rays
pointing west, south, east and north. Close every bond meeting $B_h(x)$ for
a fixed large integer $h$. This has positive probability. Require also that
no open cluster meet two distinct rays. The latter has conditional
probability at least $1-Ce^{-ch}$. Indeed, any collision must use a site
on a ray at distance $t\ge h-O(1)$ from $x$. The distance of that site to
every other ray is at least $t-O(1)$. Sum the exponential cluster-radius
tail \cite{AB,DT} over those sites. Closing prescribed bonds can only reduce
such radius probabilities. The four resulting quotient traces are connected,
disjoint and infinite, and each contains a ray starting from its corner.
By ergodicity, the sites witnessing this particular construction have
positive density.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.62cm,y=.62cm,font=\small]
\draw[step=1,black!19] (-3,-2) grid (4,3);
\fill[accent!15] (0,0) rectangle (1,1);
\draw[accent,line width=1.1pt] (0,0) rectangle (1,1);
\foreach \a/\b/\c/\d in {0/0/-3/0,1/0/1/-2,1/1/4/1,0/1/0/3}{\draw[rust,thick,-{Stealth[length=2mm]}] (\a,\b)--(\c,\d);\fill[ink] (\a,\b) circle(2.3pt);}
\node at (.5,.5) {$z$};
\node[anchor=west,align=left,text width=5.0cm] at (5.6,.5) {Four disjoint rays from the corners must all leave any bounded region containing the square. A triangular boundary offers only three vertices for them to meet.};
\end{tikzpicture}
\caption{A protected square in the proof of local recolouring freedom. The rays must be disjoint after passing to open clusters. Closing a fixed box and using the exponential subcritical cluster tail gives positive probability for this event.}
\label{fig:protected}
\end{figure}

\emph{Geometry on fixed-size tiles.}
Tile the plane by the closed squares $s j+[0,s]^2$, $j\in\mathbb Z^2$,
using a large fixed integer side $s$. For a tile $T$, let $T^{+a}$ denote
its closed $\ell^\infty$-neighbourhood of radius $as$. Call $T$ good when
both of the following tests inside $T^{+21}$ succeed.
\begin{enumerate}
\item No open path from any lattice site in $T^{+20}$ reaches
$\ell^\infty$-distance $s/100$ or greater from that site.
\item The tile contains a singleton plaquette with a singleton neighbourhood
of radius two. Its four straight rays up to their first exit from $T^{+8}$
have pairwise disjoint sets of clusters when tested in $T^{+10}$.
\end{enumerate}
The first test can stop each path at its first threshold crossing, hence is
local. Its failure probability is $O(s^2 e^{-cs})$. The second test
succeeds whenever the tile contains one of the full protected-face witnesses
above, with its initial plaquette in the tile and at least two lattice
steps from its boundary. This has probability tending to one as $s\to
\infty$ by ergodicity. Thus the probability $\varepsilon$ of a bad tile can
be made arbitrarily small. On a good tile disjointness of the four quotient
traces holds in the full configuration because a cluster meeting their prefixes
cannot leave $T^{+10}$ by the first test. The terminal clusters at the ends
of the prefixes lie outside $T^{+7}$. Every drawn quotient edge meeting
$T^{+5}$, and every edge incident to an anchor there, has diameter at most
$s/10$ for $s$ sufficiently large. Indeed each such edge is carried by two
cluster neighbourhoods and a single lattice bond. The first test bounds
the diameters of the relevant clusters by $2s/100$.

Two tiles are neighbours when they share a corner or a side. Fix $s$ so
large that almost surely, for all sufficiently large dyadic $n$, every
connected set of $m\ge C\log n$ tiles meeting $B_{3n}$ has at least $m/2$
good tiles. Here are the details of this choice. Tests at tile indices
separated by at least $50$ in the supremum norm are independent. Among any
$m/2$ bad tiles at least $m/(2\cdot50^2)$ have indices in a common residue
class modulo $50$ and are independent. A union bound over subsets therefore
bounds the probability that a given $m$-tile set is at least half bad by
$2^m\varepsilon^{m/(2\cdot50^2)}$. There are at most $8^{2m}$ connected
$m$-tile sets rooted at a given tile, by walking twice around a spanning
tree. There are $O(n^2)$ possible roots in $B_{3n}$. Choosing $s$ large
then $C$ large makes the resulting union bound summable over dyadic $n$.
Also, on the same full-probability event all drawn edges meeting $B_{3n}$
or incident to an anchor there have diameter at most $D=A\log n$, by
exponential decay, a union bound on clusters intersecting $B_{4n}$, and
the containment property of the drawing. We henceforth fix this event.

\emph{Finite windows.} Fix any infinite connected $H$ and four-colouring. Let $F_r$ be induced
in $H$ by the anchors in $B_r$, with $v(r)$ vertices and $e(r)$ edges.
For any finite plane graph $F$, form the face walks of each connected
component in its inherited drawing, ignoring the other components.
Let $t(F)$ count the directed edge incidences on walks of length at least
four. For simple connected components on at least three vertices, every
face has degree at least three, and $d-3\ge d/4$ if $d\ge4$. Euler's
formula then gives, after including components of order one or two,
\[
 t(F)\le4(3|V(F)|-|E(F)|).
\]

We claim for every integer $r\in[n,2n]$ that
\[
 t(F_r)\ge c v(r/2).
\]
The set of tiles meeting the drawing of $H$ is connected and unbounded.
Restrict their indices to those with tile centres in $B_{r-10s}$. Each
component of this restriction that meets $B_{r/2}$ reaches within two tile
widths of the boundary of $B_{r-10s}$, by connectedness of the full set.
It has at least $cr/s$ tiles and so at least half of its tiles are good.
The union of these components contains the tiles of all the anchors in
$B_{r/2}$, at most $(s+1)^2$ anchors per tile. Thus it includes at least
$c v(r/2)$ good tiles.

For each such good tile $T$, use its singleton plaquette centre $z$.
The open unit face is disjoint from $H$. A segment in $T$ from $z$ to a
point of the drawing of $H$ first encounters a boundary point of the face
$U$ of $H$ containing $z$. This supplies a directed edge incident to $U$
at distance at most one from $T$. At a vertex, take an incident edge
bounding the sector approached by the segment. A small perturbation of
the segment handles tangencies. The face walk along this directed edge has
at least four distinct consecutive directed edges. A length-two face walk
in a simple graph forces its connected component to be a single edge.
A length-three face walk is a triangle. The cyclic orders at its vertices
exclude any other edge on its side facing $U$, by connectedness of $H$.
If this side is unbounded the whole component lies in a compact triangular
disk, contrary to properness and infinitude. If the side is bounded, the
triangle would enclose $z$. All three of its edges lie in $T^{+1}$ by the
edge-length bound on good tiles. The four disjoint quotient traces from
the corners to outside $T^{+7}$ would then meet the three vertices of the
triangle, an impossibility.

These four face steps are retained in $F_r$, since all relevant stars,
including their neighbours, are in $T^{+2}\subseteq B_r$. The assigned dart
is thus counted in $t(F_r)$. A dart receives only a bounded number of tile
charges: once charged it has diameter at most $s/10$ and is within distance
one of each charging tile. This proves the claim.

\emph{Growth contradiction.} Let $K(s)$ count all finite full Kempe components over the six colour
pairs whose anchors lie entirely in $B_s$. The sum of the numbers of
components of the six two-colour restrictions to $F_r$ is at least
$3v(r)-e(r)$, since each vertex is counted three times and each edge once.
Each restricted component either equals a full component counted by $K(r)$
or has a vertex with an $H$-neighbour outside $B_r$. Every such vertex is
counted at most three times and its anchor is in $B_r\setminus B_{r-C_1D}$.
Consequently
\[
 c v(r/2)\le 3v(r)-e(r)
 \le K(r)+3\bigl(v(r)-v(r-\lceil C_1D\rceil)\bigr)
\]
after decreasing $c$. Sum for $r=n,\ldots,2n$. The differences telescope,
and monotonicity gives
\[
 c n v(n/2)\le(n+1)K(2n)+C D v(2n). \tag{C}
\]

First take $R$ dyadic and suppose $H$ meets $B_{R/32}$ at an anchor.
The component of tiles of $H$ meeting this anchor with centres restricted
to $B_{R/16-10s}$ reaches the boundary of the restriction and has at least
$cR/s$ tiles. At least half are good. Every good tile touching the drawing
of $H$ has an $H$-anchor in $T^{+1}$ by the edge-diameter bound there.
As $s$ is fixed and one anchor is in only a bounded number of such enlarged
tiles, $v(R/16)\ge cR$.

Suppose $K(R)<a v(R/16)$, with $a>0$ sufficiently small depending only on
$p$. For both $n=R/8$ and $n=R/2$, absorb the $K(2n)$ term in (C) using
$v(n/2)\ge v(R/16)$. At each scale this gives
$v(2n)\ge cR v(n/2)/\log R$. Applying the two bounds successively gives
\[
 v(R)\ge c\frac{R^2}{(\log R)^2}v(R/16)\ge c'\frac{R^3}{(\log R)^2},
\]
contradicting $v(R)\le(2R+1)^2$ for large $R$. Hence
$K(R)\ge a v(R/16)\ge cR$. For general $R$ apply the dyadic bound at
the largest power of two at most $R$, using $H\cap B_{R/64}\ne\varnothing$
in the anchor sense. In particular $K(R)\ge c v(R/32)$ as well.

At least one pair accounts for $K(R)/6$ full components inside the window.
Switch its two colours on any subset. All the resulting colourings are
distinct and agree at anchors outside $B_R$. Apply this bound in $B_{R/2}$ with $H$ meeting $B_{R/128}$. Every cluster anchored in $B_{R/2}$ is contained in $B_R$ for all large $R$ by the exponential diameter bound, so these switches preserve all colours at lattice sites outside $B_R$. As $R$ grows, one fixed pair has
infinitely many finite components. Switching an arbitrary subset gives
continuum many colourings. The finite Four Colour Theorem and compactness
give at least one proper four-colouring of each $H$.
\end{proof}

\section{Critical and supercritical percolation}
\begin{theorem}
At $p=1/2$, almost surely for every sufficiently large $R$, every infinite
connected $H\subseteq Q_p$ with an anchor in $B_{\sqrt R}$, and every proper
four-colouring of $H$, at least $R^c$ proper colourings agree with it off
$B_R$, for an absolute $c>0$. For every $1/2\le p\le1$, almost surely every
infinite connected subgraph admits infinitely many disjoint finite Kempe
switches of one pair in each of its four-colourings.
\end{theorem}
\begin{proof}
At criticality all open clusters are finite. At each scale $t=16^j$ test
for an enclosing open circuit in $B_{2t}\setminus B_t$ and an enclosing
closed dual circuit in $B_{8t}\setminus B_{4t}$. For large $j$ the full
tests are independent across scales and the two subtests use disjoint bonds.
Russo--Seymour--Welsh estimates bound the success probabilities below by a
positive constant \cite{Grimmett,kesten}. In a dyadic window $N\le R\le2N$, use
the scales with $2\sqrt{2N}\le t\le N/16$. A Chernoff bound and
Borel--Cantelli give at least $c\log N$ successes for all large dyadic $N$.
Their open circuits belong to distinct clusters because the outer dual circuit of
each successful test separates its open circuit from every later open circuit.
Each open-circuit cluster separates the quotient vertices represented
strictly inside its circuit from those represented strictly outside whenever
these are distinct from the separating cluster. This follows by lifting
paths to the original lattice. All clusters disjoint from the separating
cluster lie entirely on a single side of its open circuit.

A simple ray of $H$ starting at the prescribed anchor meets the separating
clusters in order. At least a quarter of the encountered separators use one
colour $i$. Between each consecutive two separators of colour $i$ the ray
has a vertex of some colour $j\ne i$, by properness. Among those choices,
at least one third use the same $j$. Fix $k\notin\{i,j\}$. Each chosen
vertex's $(j,k)$-component is trapped between the two $i$-separators,
so it is finite and entirely inside $B_R$. Distinct gaps give distinct
components. Independent switches now give at least $2^{c\log R}$ colourings.
Taking arbitrarily large $R$ and one colour pair occurring infinitely often
also gives the qualitative statement.

For $p>1/2$ there is an infinite open cluster $C$. There are almost surely
arbitrarily large enclosing open circuits about the origin, by comparison
with critical percolation. All sufficiently large ones belong to $C$, since
a ray from a fixed site of $C$ meets each. Thus every component of
$Q_p\setminus\{C\}$ is finite. Every infinite connected $H$ contains $C$,
and its deletion from $H$ leaves infinitely many finite components, each
with a neighbour of $C$. In any proper colouring infinitely many such
neighbours have one colour $j$ distinct from the colour $i$ of $C$. For
$k\notin\{i,j\}$ this gives infinitely many distinct finite $(j,k)$-components.
A proper four-colouring exists also in this case by compactness, since each
finite subgraph of the simple quotient is a minor of a finite grid subgraph
using finite tree connections in its finitely many branch sets.
\end{proof}

\section{Sharpness of the three growth regimes}
For a fixed subgraph and colouring write $N(R)$ for the number of proper
colourings agreeing with it on all represented lattice sites outside $B_R$.
The ensuing examples may all be required to contain the cluster of the
origin. They show the worst-case orders of $\log N(R)$ are sharp.

In the subcritical case consider the connected quotient trace of the
positive horizontal lattice ray from the origin. It has infinitely many
vertices. Every cluster anchored in $B_R$ has diameter at most $C\log R$
eventually, by exponential decay and a union bound. Every vertex of this
trace anchored there must therefore meet the original ray before distance
$R+C\log R$. Thus the trace has $O(R)$ anchors in $B_R$ and $N(R)\le4^{O(R)}$.

At criticality let $H$ be any infinite graph-geodesic ray from the origin
cluster in the locally finite quotient. Almost surely, for all large dyadic
$R$ there is an open circuit surrounding $B_R$ within $B_{R^2}$, by
independent annular tests and the Russo--Seymour--Welsh bound. Let $C_*$ be
its cluster. The ray must meet $C_*$. No subsequent vertex can meet $B_R$,
since a simple ray would then have to revisit $C_*$ to reach infinity.
The number of vertices preceding or equal to $C_*$ is its graph distance
from the origin cluster plus one.

Put passage time zero on open bonds and one on closed bonds. Every lattice
path from $0$ to $\partial B_{R^2}$ hits the open circuit, so that the graph
distance to $C_*$ is at most $T(0,\partial B_{R^2})$, the minimum total
passage time of such a lattice path. For these critical zero--one weights,
Damron, Lam and Wang bound both the expectation and variance of
$T(0,\partial B_{2^m})$ by $Cm$ \cite[Theorems 1.2 and 1.5]{DLW}.
Chebyshev's inequality at $m=k^2$, followed by Borel--Cantelli and
monotonicity, gives $T(0,\partial B_r)=O(\log r)$ almost surely.
Consequently $H$ has $O(\log R)$ vertices meeting $B_R$ on dyadic scales
and hence on all scales, giving $N(R)\le 4^{O(\log R)}$.

If $1/2<p<1$, the infinite cluster $C$ has infinitely many quotient
neighbours. Indeed infinitely many singletons occur by ergodicity, while
every component of $Q_p\setminus\{C\}$ is finite. Finitely many neighbours
would force $Q_p$ finite. Fix any deterministic nondecreasing
$g(R)\to\infty$. Retain a star at $C$ with leaves chosen successively
at anchor distances so large that at most $g(R)$ leaves have anchors in
$B_R$ eventually. A fixed finite path can attach the origin cluster.
The colour of $C$ is fixed by agreement off any finite box, giving
$\log N(R)\le (g(R)+O(1))\log 4$. As $g$ is arbitrary and each
individual $N(R)$ diverges by the preceding theorem, this gives the
supercritical assertion. At $p=1$ the quotient is a single vertex.

\endgroup
\par\FloatBarrier\Needspace{8\baselineskip}
\section{Area-order recolouring on the full map}
Here $B$ is a square of lattice sites, $|B|$ its site count, and two colourings agreeing off $B$ agree at every represented site outside $B$.
\begin{proposition}
Fix $0<p<1$. Almost surely, for every proper four-colouring of the entire $Q_p$, the number of proper colourings agreeing with it off $B=[-n,n]^2$ is at least
\[
    2^{\big((1-p)^{12}/6-o(1)\big)|B|}.
\]
The error is uniform over the initial colouring.
\end{proposition}
\begin{proof}
Make a finite graph whose vertices are the global clusters meeting $B$ and whose edges are the distinct adjacencies witnessed by bonds in $B$. To see planarity, join the finitely many required sites of each cluster by a finite open tree, even for an infinite cluster, and contract the trees. Every unit face inside $B$ all of whose four sites are singletons remains a quadrangular face. The trees can be drawn in arbitrarily thin lattice-edge neighbourhoods, and for these four vertices the original four cycle edges are the only representatives of their corresponding adjacencies. The count of such faces divided by $|B|$ tends to $(1-p)^{12}$, since exactly twelve bonds incident with the square's four sites must be closed. By Euler's formula $3v-e$ for the finite graph is at least the number of such quadrangles in the inherited drawing of this connected graph. Summing component counts over the six two-colour restrictions gives at least $3v-e$. At most $3|\partial B|$ counted components can touch clusters meeting the inner boundary of $B$. Each other component is a full Kempe component of $Q_p$ with all its lattice sites in $B$, since any missing edge or excursion of one of its clusters must touch that boundary. At least one pair of colours accounts for one sixth of the remaining components. Arbitrary subsets can be switched independently. This proves the bound. Conversely a colour assignment agreeing off $B$ has at most $4^{|B|}$ choices, since every changed cluster must lie entirely in $B$. Thus the logarithm of the full-map count has order $|B|$ for every $0<p<1$.
\end{proof}

\par\FloatBarrier\Needspace{8\baselineskip}

\par\smallskip\noindent\textit{Provenance.} ChatGPT generated this proposed proof in response to questions posed by Jonathan Noel. The draft is offered for independent mathematical review.

\end{document}